\documentclass[12pt]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\newtheoremstyle{plainsl}
{8pt plus 2pt minus 4pt}
{8pt plus 2pt minus 4pt}
{\slshape}
{0pt}
{\bfseries}
{.}
{5pt plus 1pt minus 1pt}
{}
\theoremstyle{plainsl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\newcommand{\LT}{\operatorname{LT}}
\newcommand{\id}{{\operatorname{id}}}
\newcommand{\Des}{\operatorname{Des}}
\newcommand{\des}{\operatorname{des}}

\newcommand{\spr}{\operatorname{spr}}

\title{Splitting a Polynomial into Linear Factors after an Injective Ring Extension}
\author{GPT-5.5, with prompting by Darij Grinberg}
\date{\today}

\begin{document}

\maketitle

\begin{quote}
\textbf{Abstract.}
We show that each univariate polynomial $P = p_0 + p_1 X + \cdots + p_m X^m \in R[X]$ over a commutative ring $R$ can be factored into linear factors over a suitable commutative ring extension $S$ of $R$. The proof proceeds by universal construction: $S$ is defined as the tensor product $R \otimes_{C_m} B_m$, where $B_m$ is the polynomial ring $\ZZ[a_1, b_1, a_2, b_2, \ldots, a_m, b_m]$, and where $C_m$ is its subring generated by its ``homogenized elementary symmetric polynomials'' $E_r=\sum_{\substack{I\subseteq [m];\\ |I|=r}} \prod_{i\in I}a_i\prod_{i\notin I}b_i$ for all $0 \leq r \leq m$. The injectivity of the structure homomorphism $R \to S$ is deduced from a combinatorial study of the diagonal subring of $B_m$. In the process, a homogeneous variant of the Garsia--Stanton basis is constructed, and some classical properties of symmetric polynomials are recovered.
\medskip

\textbf{Manifest.} {This is an answer to \url{https://mathoverflow.net/questions/429134}, generated by GPT-5.5 with significant shepherding and editing (using GPT-5.6 Sol in the final stages). I still intend to write up this argument in my own words and possibly extend it to an expository paper due to its many connections to algebraic combinatorics.}\footnote{This work is in the public domain. \\ I thank Victor Reiner and Brendon Rhoades for help with finding precedents in the literature. --Darij}
\end{quote}

All rings in this note are commutative and unital, and all ring homomorphisms preserve the unity.

A small notational warning: if $x_1,x_2,\ldots,x_N$ are indeterminates, then
$\ZZ[x_1,x_2,\ldots,x_N]$ denotes a polynomial ring. If $u_1,u_2,\ldots,u_N$ are elements of some ring $B$, then
$\ZZ[u_1,u_2,\ldots,u_N]\subseteq B$ denotes the subalgebra generated by these elements. Such a subalgebra need not be a polynomial ring unless this is proved.

\section{\label{sec:ABC}The universal splitting map is split}

Fix a positive integer $m$. Set
\[
        B_m=\ZZ[a_1,b_1,a_2,b_2,\ldots,a_m,b_m],
\]
the polynomial ring in the $2m$ indeterminates $a_1,b_1,a_2,b_2,\ldots,a_m,b_m$ over $\ZZ$.
For each subset $I\subseteq [m]:=\{1,2,\ldots,m\}$, define the monomial
\[
        z_I=\prod_{i\in I}a_i\prod_{i\notin I}b_i\in B_m .
\]
For $0\leq r\leq m$, define
\[
        E_r=\sum_{\substack{I\subseteq [m];\\ |I|=r}} z_I .
\]
We refer to these polynomials $E_0, E_1, \ldots, E_m$ as the \emph{homogenized elementary symmetric polynomials}.
For example,
\begin{align*}
E_0 &= z_\varnothing = b_1 b_2 \cdots b_m; \\
E_1 &= \sum_{i=1}^m z_{\left\{i\right\}}
= a_1 b_2 b_3 \cdots b_m + b_1 a_2 b_3 \cdots b_m + b_1 b_2 a_3 \cdots b_m + \cdots + b_1 b_2 \cdots b_{m-1} a_m; \\
E_2 &= \sum_{1\leq i<j\leq m} z_{\left\{i,j\right\}}
= \sum_{1\leq i<j\leq m} b_1 b_2 \cdots b_{i-1} a_i b_{i+1} b_{i+2} \cdots b_{j-1} a_j b_{j+1} b_{j+2} \cdots b_m; \\
\cdots; \\
E_m &= z_{[m]} = a_1 a_2 \cdots a_m.
\end{align*}

We observe the following:
\begin{proposition}\label{prop:hg-vieta}
We have
\begin{align}
        \sum_{j=0}^m E_jX^j
        =
        \prod_{r=1}^m (a_rX+b_r)
        \qquad \text{ in the univariate polynomial ring } B_m[X].
        \label{prop:hg-vieta:1}
\end{align}
\end{proposition}

\begin{proof}
This is a homogeneous form of Vi\`ete's theorem.
The proof is easy:
Multiply the right hand side and collect terms with like powers of $X$.
\end{proof}


Let
\[
        C_m=\ZZ[E_0,E_1,\ldots,E_m]\subseteq B_m .
\]
At this point, $C_m$ means the subalgebra of $B_m$ generated by
$E_0,E_1,\ldots,E_m$. Lemma~\ref{lem:alg-independent} will show that this subalgebra is actually a polynomial ring over $\ZZ$ on these generators.

The main claim is the following.

\begin{theorem}[splitting theorem]\label{thm:splitting}
The inclusion
\[
        C_m\hookrightarrow B_m
\]
is split as a $C_m$-module homomorphism. Equivalently, there is a $C_m$-linear map
\[
        \rho:B_m\to C_m
\]
whose restriction to $C_m$ is the identity.
\end{theorem}

The proof of this theorem will be delivered at the end of Subsection~\ref{subsec:split-pf}.

\subsection{Algebraic independence of the \texorpdfstring{$E_r$}{Er}'s}

\begin{lemma}\label{lem:alg-independent}
The elements $E_0,E_1,\ldots,E_m$ are algebraically independent over $\ZZ$. Hence
\[
        C_m=\ZZ[E_0,E_1,\ldots,E_m]
\]
is a polynomial ring over $\ZZ$ on the displayed generators.
\end{lemma}

We will give one proof of this lemma now, and a different one later on.

\begin{proof}[First proof of Lemma~\ref{lem:alg-independent}.]
We will use the theory of monomial orders (\cite[\S 2.2]{CoxLittleOShea2025}, \cite[\S 1.1]{deGraaf}).
If a monomial order has been chosen in a polynomial ring, then $\LT(f)$ denotes the leading monomial of a nonzero polynomial $f$, not including its coefficient. For a monomial $M$ and a variable $x$, we write $\nu_x(M)$ for the exponent of $x$ in $M$.

Choose any monomial order on $B_m$. For each $r$, write
\[
        \LT(E_r)=z_{I_r}
\]
for some $r$-element subset $I_r\subseteq [m]$.

We claim that
\[
        I_0\subset I_1\subset\cdots\subset I_m .
\]
Indeed, suppose that $I_r\not\subseteq I_{r+1}$ for some $0\leq r<m$. Choose
\[
        x\in I_r\setminus I_{r+1},
        \qquad
        y\in I_{r+1}\setminus I_r.
\]
Put
\[
        I_r'=(I_r\setminus\{x\})\cup\{y\},
        \qquad
        I_{r+1}'=(I_{r+1}\setminus\{y\})\cup\{x\}.
\]
Then
\[
        z_{I_r}z_{I_{r+1}}=z_{I_r'}z_{I_{r+1}'}.
\]
But $z_{I_r}>z_{I_r'}$ and $z_{I_{r+1}}>z_{I_{r+1}'}$ by the definition of the leading monomial. Multiplicativity of the monomial order gives
\[
        z_{I_r}z_{I_{r+1}}>z_{I_r'}z_{I_{r+1}'},
\]
a contradiction to the previous equality. This proves the claim.

A chain with one $r$-element set for each $r$ is obtained by adding the elements of $[m]$ in some order. Relabeling the indices $1,2,\ldots,m$, we may therefore assume
\[
        I_r=\{1,2,\ldots,r\} \qquad \text{for all } 0 \leq r \leq m.
\]
Hence
\[
        \LT(E_r)=M_r:=a_1a_2\cdots a_r b_{r+1}b_{r+2}\cdots b_m .
\]
For\footnote{We set $\NN := \{0,1,2,\ldots\}$.} $\mathbf k=(k_0,k_1,\ldots,k_m)\in\NN^{m+1}$, the leading monomial of
\[
        E^{\mathbf k}:=E_0^{k_0}E_1^{k_1}\cdots E_m^{k_m}
\]
is therefore
\[
        M^{\mathbf k}:=M_0^{k_0}M_1^{k_1}\cdots M_m^{k_m}.
\]
The exponents of the variables in $M^{\mathbf k}$ determine $\mathbf k$: namely,
\[
        k_0=\nu_{b_1}(M^{\mathbf k}),
\]
\[
        k_i=\nu_{a_i}(M^{\mathbf k})-\nu_{a_{i+1}}(M^{\mathbf k})
        \qquad(1\leq i<m),
\]
and
\[
        k_m=\nu_{a_m}(M^{\mathbf k}).
\]
Thus the monomials $M^{\mathbf k}$ are pairwise distinct. Therefore the elements $E^{\mathbf k}$ are $\ZZ$-linearly independent, since each has a distinct leading monomial with coefficient $1$. This proves algebraic independence.
\end{proof}

\begin{remark}\label{rem:specific-order-alg-indep}
The proof of Lemma~\ref{lem:alg-independent} was written so that it works with any monomial order. If one only wants a quick proof of algebraic independence, one can instead choose a specific lexicographic order, for example
\[
        a_1>a_2>\cdots>a_m>b_1>b_2>\cdots>b_m.
\]
Then
\[
        \LT(E_r)=a_1a_2\cdots a_r b_{r+1}b_{r+2}\cdots b_m
\]
immediately, and the distinct-leading-monomial argument for the products
$E_0^{k_0}\cdots E_m^{k_m}$ goes through without the preliminary chain argument.
\end{remark}

\subsection{The diagonal subring and chain monomials}

Give $B_m$ the $\ZZ^m$-grading determined by
\[
        \deg a_i=\deg b_i=\varepsilon_i,
\]
where $\varepsilon_1,\varepsilon_2,\ldots,\varepsilon_m$ is the standard basis of $\ZZ^m$. Let
\[
        \delta=(1,1,\ldots,1)\in\ZZ^m.
\]
Each $z_I$ and each $E_r$ has multidegree $\delta$. Define the diagonal subring
\[
        A_m=\bigoplus_{n\geq0}(B_m)_{n\delta},
\]
where $(B_m)_\gamma$ denotes the $\gamma$-th degree component of $B_m$.
This is a subring of $B_m$, because the product of two homogeneous elements of multidegrees
$n\delta$ and $n'\delta$ is homogeneous of multidegree $(n+n')\delta$.

A monomial of $B_m$ is called \emph{diagonal of diagonal degree $n$} if it has multidegree $n\delta$. Equivalently, it has the form
\[
        \prod_{i=1}^m a_i^{h_i}b_i^{n-h_i}
\]
for a uniquely determined vector
\[
        h=(h_1,h_2,\ldots,h_m)\in\{0,1,\ldots,n\}^m .
\]
This vector $h$ is called the \emph{height vector} of the diagonal monomial, and its entries $h_i$ are called the \emph{heights} of the respective labels $i$. Thus
\[
        h_i=\nu_{a_i}(M)
\]
for a diagonal monomial $M$ of diagonal degree $n$ (where $\nu_x(M)$ denotes the exponent of a variable $x$ in $M$); equivalently, the exponent of $b_i$ in $M$ is $n-h_i$.
Clearly,
the diagonal monomials (of all diagonal degrees $n$) form a basis of the $\ZZ$-module $A_m$.

A \emph{chain monomial} will mean a product
\[
        z_{I_1}z_{I_2}\cdots z_{I_n}
\]
where the subsets $I_1,I_2,\ldots,I_n$ form a multichain under inclusion (i.e., any $i$ and $j$ satisfy $I_i \subseteq I_j$ or $I_j \subseteq I_i$). Since the ring is commutative, the order of the factors is immaterial. When convenient, we write such a monomial in the form $z_{I_1}z_{I_2}\cdots z_{I_n}$ with
\[
        I_n\subseteq I_{n-1}\subseteq\cdots\subseteq I_1.
\]
Note that $n=0$ is allowed.

\begin{lemma}\label{lem:diagonal-chain-span}
The subring $A_m$ is generated, as a $\ZZ$-algebra, by the $2^m$ monomials
\[
        z_I\qquad(I\subseteq [m]).
\]
Moreover, the chain monomials are precisely the ordinary monomial basis of $A_m$ written in this generating set. In particular, they form a $\ZZ$-basis of $A_m$.
\end{lemma}

\begin{proof}
Each $z_I$ has multidegree $\delta$, so the subring generated by the $z_I$'s is contained in $A_m$.

Conversely, consider a monomial of multidegree $n\delta$. Such a monomial has the form
\[
        \prod_{i=1}^m a_i^{h_i}b_i^{n-h_i}
\]
for a unique vector
\[
        h=(h_1,h_2,\ldots,h_m)\in\{0,1,\ldots,n\}^m .
\]
For each $s\in\{1,2,\ldots,n\}$, set
\[
        I_s(h)=\{i\in[m]\mid h_i\geq s\}.
\]
Then
\[
        I_n(h)\subseteq I_{n-1}(h)\subseteq\cdots\subseteq I_1(h)
\]
and
\[
        \prod_{s=1}^n z_{I_s(h)}
        =\prod_{i=1}^m a_i^{h_i}b_i^{n-h_i}.
\]
Thus every diagonal monomial is a chain monomial in the $z_I$'s. Conversely, every chain monomial is visibly a diagonal monomial.\footnote{And it is easy to see that distinct chains $\left(I_1, I_2, \ldots, I_n\right)$ lead to different chain monomials $z_{I_1} z_{I_2} \cdots z_{I_n}$: indeed, the length $n$ of the chain is the diagonal degree of the chain monomial, and each exponent $h_i = \nu_{a_i}(z_{I_1} z_{I_2} \cdots z_{I_n})$ is the number of subsets $I_1, I_2, \ldots, I_n$ that contain $i$, which (because of the chain condition $I_n \subseteq I_{n-1} \subseteq \cdots \subseteq I_1$) entails that the first $h_i$ sets $I_1, I_2, \ldots, I_{h_i}$ contain $i$ while the remaining $n - h_i$ sets $I_{h_i+1}, I_{h_i+2}, \ldots, I_n$ do not. Thus, from the monomial $z_{I_1} z_{I_2} \cdots z_{I_n}$, we can tell which $i$'s lie in which $I_j$'s.}
The ordinary monomials in the $a_i$'s and $b_i$'s form a $\ZZ$-basis of $B_m$, so the diagonal monomials form a $\ZZ$-basis of $A_m$.
Hence the chain monomials form a $\ZZ$-basis of $A_m$.
\end{proof}

We shall also use the elementary straightening identity
\begin{equation}\label{eq:straightening-z}
        z_Iz_J=z_{I\cap J}z_{I\cup J}
        \qquad(I,J\subseteq[m]),
\end{equation}
which holds directly in $A_m$, since both sides have the same exponent of each variable $a_i$ and $b_i$.

\begin{remark}[Hibi-ring context, not used in the proof]\label{rem:hibi-context}
One standard way to package Lemma~\ref{lem:diagonal-chain-span} and \eqref{eq:straightening-z} is by introducing the polynomial ring
\[
        T_m=\ZZ[y_I\mid I\subseteq[m]]
\]
and the ideal $J_m$ generated by
\[
        y_Iy_J-y_{I\cap J}y_{I\cup J}
        \qquad(I,J\subseteq[m]).
\]
Then the map
\[
        T_m/J_m\longrightarrow A_m,
        \qquad y_I\longmapsto z_I,
\]
is an isomorphism. This is the Hibi ring of the Boolean lattice $2^{[m]}$; see Hibi \cite{Hibi1987}. We shall not need this presentation below.
\end{remark}

\subsection{A bijection between monomials and pairs of permutations and tuples}

Recall that the symmetric group $S_m$ consists of the permutations of $[m] := \{1,2,\ldots,m\}$.
We write permutations in one-line notation; for example, $31524$ or $(3,1,5,2,4)$ is a permutation in $S_5$. (We shall occasionally omit commas and parentheses in this way.)
In particular, $12\cdots m$ is the identity permutation in $S_m$.

For a permutation $\pi=(\pi_1,\pi_2,\ldots,\pi_m)\in S_m$, set
\[
        \Des(\pi)=\{s\in\{1,2,\ldots,m-1\}\mid \pi_s>\pi_{s+1}\},
        \qquad
        \des(\pi)=|\Des(\pi)|.
\]
For $0\leq j\leq m$, write
\[
        P_j^\pi=\{\pi_1,\pi_2,\ldots,\pi_j\},
\]
so that $P_0^\pi=\varnothing$ and $P_m^\pi=[m]$. Define the \emph{homogenized Garsia--Stanton descent monomial}
\[
        u_\pi=\prod_{s\in\Des(\pi)} z_{P_s^\pi}\in A_m .
\]
Thus $u_{12\cdots m}=1$.

Given $\pi\in S_m$ and $\mathbf i=(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$, put
\begin{equation}\label{eq:M-pi-i}
        M_{\pi,\mathbf i}
        =u_\pi\prod_{j=0}^m \left(z_{P_j^\pi}\right)^{i_j}.
\end{equation}
This is a chain monomial, of diagonal degree
\[
        \des(\pi)+i_0+i_1+\cdots+i_m .
\]

If $h=(h_1,h_2,\ldots,h_m)\in\ZZ^m$, then the \emph{sorting permutation} of $h$, denoted
$\spr(h)$, will mean the permutation in $S_m$ obtained by listing the labels
$1,2,\ldots,m$ in decreasing order of their heights $h_i$, breaking ties
in increasing order of the labels. That is, $\spr(h)$ is the unique permutation
$\pi \in S_m$ satisfying
\begin{align}
        h_{\pi_1}\geq h_{\pi_2}\geq\cdots\geq h_{\pi_m}
\label{eq.spr.1}
\end{align}
and
\begin{align}
\text{ if $h_{\pi_s}=h_{\pi_{s+1}}$, then }
\pi_s<\pi_{s+1}.
\label{eq.spr.2}
\end{align}
(This is related to the notion of standardization in combinatorics,
but not literally the same; we use the name ``sorting permutation'' to avoid confusion.)

\begin{lemma}[height vector of the distinguished chain monomial]\label{lem:spr-of-M}
Let $\pi\in S_m$ and $\mathbf i=(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$. Let $h$ be the height vector of the chain monomial $M_{\pi,\mathbf i}$. Then
\[
        \spr(h)=\pi .
\]
\end{lemma}

\begin{proof}
We analyze the height vector $h = (h_1, h_2, \ldots, h_m)$ of $M_{\pi,\mathbf i}$.
For $1\leq s\leq m$, put
\[
        d_s^\pi=\#\{q\in\Des(\pi)\mid q\geq s\},
        \qquad
        g_s=i_s+i_{s+1}+\cdots+i_m .
\]
The factor $u_\pi$ contributes $d_s^\pi$ to the height of the label $\pi_s$, while the prefix factors
\[
        \prod_{j=0}^m \left(z_{P_j^\pi}\right)^{i_j}
\]
contribute $g_s$ to the height of the same label. Hence
\begin{equation}\label{eq:height-of-M-pi-i}
        h_{\pi_s}=d_s^\pi+g_s
        \qquad(1\leq s\leq m).
\end{equation}
The sequence $g_1,g_2,\ldots,g_m$ is weakly decreasing. The sequence
$d_1^\pi,d_2^\pi,\ldots,d_m^\pi$ is also weakly decreasing; more precisely,
\[
        d_s^\pi=d_{s+1}^\pi+1 \quad\text{if } s\in\Des(\pi),
        \qquad
        d_s^\pi=d_{s+1}^\pi \quad\text{if } s\notin\Des(\pi).
\]
Thus \eqref{eq:height-of-M-pi-i} gives
\[
        h_{\pi_1}\geq h_{\pi_2}\geq\cdots\geq h_{\pi_m}.
\]
Moreover, if $s\in\Des(\pi)$, then $d_s^\pi=d_{s+1}^\pi+1$, whence
\[
        h_{\pi_s}>h_{\pi_{s+1}}.
\]
If equality $h_{\pi_s}=h_{\pi_{s+1}}$ occurs, then therefore $s\notin\Des(\pi)$, so $\pi_s<\pi_{s+1}$. This is exactly the rule defining the sorting permutation: list the labels in decreasing height, and break equal-height ties increasingly. Hence $\spr(h)=\pi$.
\end{proof}

\begin{lemma}[labelled-antichain bijection]\label{lem:ppartition-bijection}
The map
\[
        (\pi,\mathbf i)\longmapsto M_{\pi,\mathbf i}
\]
is a bijection from
\[
        \{(\pi,\mathbf i)\mid \pi\in S_m,\  \mathbf i\in\NN^{m+1}\}
\]
to the set of all chain monomials in $A_m$.
More precisely, for each $n\geq0$, it restricts to a bijection from the pairs satisfying
\[
        \des(\pi)+i_0+i_1+\cdots+i_m=n
\]
to the chain monomials of diagonal degree $n$.
\end{lemma}

\begin{proof}
\textit{Well-definedness.}
For a fixed pair $(\pi,\mathbf i)$, the sets
\[
        P_0^\pi\subseteq P_1^\pi\subseteq\cdots\subseteq P_m^\pi
\]
form a chain. The additional factors appearing in $u_\pi$ are among the same sets $P_s^\pi$. Hence $M_{\pi,\mathbf i}$ is a chain monomial. Its diagonal degree is
\[
        \des(\pi)+i_0+i_1+\cdots+i_m,
\]
since each $z_I$ has diagonal degree $1$.

\textit{Surjectivity.}
Let a chain monomial of diagonal degree $n$ be given. By Lemma~\ref{lem:diagonal-chain-span}, it has a unique height vector
\[
        h=(h_1,h_2,\ldots,h_m)\in\{0,1,\ldots,n\}^m,
\]
where the monomial is
\[
        \prod_{i=1}^m a_i^{h_i}b_i^{n-h_i}.
\]
Let
\[
        \pi=\spr(h)
\]
be the sorting permutation of $h$. Thus $\pi$ lists the labels in decreasing
order of their heights, breaking ties increasingly:
\[
        h_{\pi_1}\geq h_{\pi_2}\geq\cdots\geq h_{\pi_m},
\]
and if $h_{\pi_s}=h_{\pi_{s+1}}$, then $\pi_s<\pi_{s+1}$.

For $1\leq s\leq m$, put
\[
        d_s^\pi=\#\{q\in\Des(\pi)\mid q\geq s\}.
\]
This sequence $(d_1^\pi, d_2^\pi, \ldots, d_m^\pi)$ is the ``descent staircase'' of $\pi$: it drops by $1$ exactly at those $s$ that are descents of $\pi$.
Now define
\[
        g_s=h_{\pi_s}-d_s^\pi\qquad(1\leq s\leq m).
\]
We claim that
\begin{equation}
        g_1\geq g_2\geq\cdots\geq g_m\geq0.
\label{pf.lem:ppartition-bijection.g-dec}
\end{equation}
Indeed, if $s\notin\Des(\pi)$, then $d_s^\pi=d_{s+1}^\pi$, and the inequality $g_s\geq g_{s+1}$ follows from $h_{\pi_s}\geq h_{\pi_{s+1}}$. If $s\in\Des(\pi)$, then $\pi_s>\pi_{s+1}$; by the tie-breaking rule this forces
$h_{\pi_s}>h_{\pi_{s+1}}$, whence
$h_{\pi_s}\geq h_{\pi_{s+1}}+1$. Since $d_s^\pi=d_{s+1}^\pi+1$ in this case, we again get $g_s\geq g_{s+1}$. Finally, from $d_m^\pi=0$, we obtain
$g_m=h_{\pi_m}\geq0$.
Thus, \eqref{pf.lem:ppartition-bijection.g-dec} is proved.

Set
\[
        i_s=g_s-g_{s+1}\qquad(1\leq s<m),
\]
\[
        i_m=g_m,
\]
and
\[
        i_0=n-\des(\pi)-g_1.
\]
The last integer $i_0$ is nonnegative, since $g_1=h_{\pi_1}-\des(\pi)$ and $h_{\pi_1}\leq n$. These formulas give a vector
$\mathbf i = (i_0, i_1, \ldots, i_m) \in\NN^{m+1}$,
since \eqref{pf.lem:ppartition-bijection.g-dec} yields that $i_1, i_2, \ldots, i_m$ are nonnegative as well.
Moreover, $i_0 + i_1 + \cdots + i_m = n-\des(\pi)$, whence $\des(\pi) + i_0 + i_1 + \cdots + i_m = n$; in other words, the monomial $M_{\pi,\mathbf i}$ has diagonal degree $n$.

For $1\leq s\leq m$, the height of $M_{\pi,\mathbf i}$ at the label $\pi_s$ is
\[
        d_s^\pi+i_s+i_{s+1}+\cdots+i_m.
\]
By the definition of the $i$'s, this equals $d_s^\pi+g_s=h_{\pi_s}$.
Hence $M_{\pi,\mathbf i}$ has the same height vector as the original chain monomial, and it also has diagonal degree $n$. These data determine a diagonal monomial, so $M_{\pi,\mathbf i}$ is the original chain monomial.
So our original chain monomial has the form $M_{\pi,\mathbf i}$ for some $\pi\in S_m$ and $\mathbf i\in\NN^{m+1}$.
This proves the surjectivity of the map in the lemma.

\textit{Injectivity.}
We show that the pair $(\pi,\mathbf i)$ can be recovered from the monomial $M_{\pi,\mathbf i}$. Let $h$ be its height vector, and let $n$ be its diagonal degree. By Lemma~\ref{lem:spr-of-M}, the sorting permutation of $h$ is $\pi$. Thus $\pi$ is recovered from the monomial.

Once $\pi$ is known, its descent staircase $d_s^\pi$ is known. Define
\[
        g_s=h_{\pi_s}-d_s^\pi\qquad(1\leq s\leq m).
\]
For the monomial $M_{\pi,\mathbf i}$, equation~\eqref{eq:height-of-M-pi-i} says precisely that
\[
        g_s=i_s+i_{s+1}+\cdots+i_m.
\]
Hence the successive differences recover
\[
        i_s=g_s-g_{s+1}\qquad(1\leq s<m),
        \qquad
        i_m=g_m.
\]
Finally,
\[
        i_0=n-\des(\pi)-g_1,
\]
because $n$ is the diagonal degree of $M_{\pi,\mathbf i}$ and $\des(\pi)+g_1=\des(\pi)+i_1+\cdots+i_m$ is the contribution of all factors other than $(z_{P_0^\pi})^{i_0}$. Thus all entries of $\mathbf i$ are recovered. Therefore two different pairs $(\pi,\mathbf i)$ cannot give the same chain monomial.
This proves the injectivity of the map in the lemma.
\end{proof}

\begin{remark}[Stanley's fundamental theorem on $P$-partitions]\label{rem:ppartition-context}
Lemma~\ref{lem:ppartition-bijection} is precisely the antichain case of Stanley's fundamental theorem on $P$-partitions \cite[Lemma 3.15.3]{StanleyEC1}. A function $h:[m]\to\{0,1,\ldots,n\}$ is a $P$-partition for the labelled antichain on $[m]$, since there are no order relations. Sorting $h$ gives a unique permutation $\pi$; the tie-breaking rule produces the strict inequalities at descents of $\pi$. Subtracting the descent staircase $d_s^\pi$ leaves an ordinary partition $g_1\geq\cdots\geq g_m\geq0$, whose successive differences are the numbers $i_1,i_2,\ldots,i_m$; the number $i_0$ records the unused vertical room up to $n$.
\end{remark}

\begin{remark}[Eulerian identity from the bijection]\label{rem:eulerian-from-bijection}
Comparing cardinalities in Lemma~\ref{lem:ppartition-bijection} for fixed diagonal degree $n$ gives Worpitzky's identity
\[
        (n+1)^m
        =
        \sum_{\pi\in S_m}
        \binom{n-\des(\pi)+m}{m},
\]
where the binomial coefficient is interpreted as $0$ when $n-\des(\pi)<0$. Indeed, the left hand side counts height vectors
$h\in\{0,1,\ldots,n\}^m$, while for a fixed $\pi$ the number of
$(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$ satisfying
$i_0+\cdots+i_m=n-\des(\pi)$ is the displayed binomial coefficient. Equivalently,
\[
        \sum_{n\geq0}(n+1)^m t^n
        =
        \frac{\sum_{\pi\in S_m}t^{\des(\pi)}}{(1-t)^{m+1}}.
\]
Conversely, if one already knows this identity, then in Lemma~\ref{lem:ppartition-bijection} it would be enough to prove either surjectivity or injectivity for each fixed $n$; the equality of the finite cardinalities would force the other property by the pigeonhole principle.
\end{remark}

\subsection{Triangularity and freeness}\label{subsec:triangularity}

Our next goal is to show that the chain monomials $M_{\pi, \mathbf i}$ are
the leading monomials of the polynomials $u_\pi E_{\mathbf i}$ with respect
to a certain partial order on diagonal monomials. We shall now define this order.
It is useful to keep in mind that this order is \textbf{not a monomial order}.
It is only an order on the basis of diagonal chain monomials of a fixed
diagonal degree; it does not respect multiplication.

The \emph{decreasing rearrangement} of any $m$-tuple
$h =(h_1,h_2,\ldots,h_m) \in \ZZ^m$ is defined to be the $m$-tuple
$h^\downarrow=(h^\downarrow_1\geq h^\downarrow_2\geq\cdots\geq h^\downarrow_m)$
that contains the same entries as $h$ but sorted in weakly decreasing
order. For instance, $(2, 5, 2, 7)^\downarrow = (7, 5, 2, 2)$.
We note the following simple fact:

\begin{lemma} \label{lem:spr-and-rear-inj}
Let $h=(h_1,h_2,\ldots,h_m)$ and $k=(k_1,k_2,\ldots,k_m)$ be two $m$-tuples
in $\ZZ^m$.
If $\spr(h) = \spr(k)$ and $h^\downarrow = k^\downarrow$,
then $h = k$.
\end{lemma}

\begin{proof}
Let $\pi = \spr(h) = \spr(k)$.
Then, from \eqref{eq.spr.1}, we see that
$h^\downarrow = (h_{\pi_1}, h_{\pi_2}, \ldots, h_{\pi_m})$.
Likewise,
$k^\downarrow = (k_{\pi_1}, k_{\pi_2}, \ldots, k_{\pi_m})$.
Thus, from $h^\downarrow = k^\downarrow$, we obtain
$(h_{\pi_1}, h_{\pi_2}, \ldots, h_{\pi_m})
= (k_{\pi_1}, k_{\pi_2}, \ldots, k_{\pi_m})$.
Since $\pi$ is a permutation of $[m]$, this gives $h_i=k_i$ for every label $i$. Thus $h=k$.
\end{proof}

Let $h=(h_1,h_2,\ldots,h_m)$ and $k=(k_1,k_2,\ldots,k_m)$ be two height vectors with
entries in $\{0,1,\ldots,n\}$.  Let
\[
        h^\downarrow=(h^\downarrow_1\geq h^\downarrow_2\geq\cdots\geq h^\downarrow_m)
        \qquad \text{and} \qquad
        k^\downarrow=(k^\downarrow_1\geq k^\downarrow_2\geq\cdots\geq k^\downarrow_m)
\]
be their decreasing rearrangements.  We say that
$h^\downarrow$ is \emph{dominated by} $k^\downarrow$ if
\[
        h^\downarrow_1+\cdots+h^\downarrow_q
        \leq
        k^\downarrow_1+\cdots+k^\downarrow_q
        \qquad\text{for every }q\in\{1,2,\ldots,m\}.
\]

We define the \emph{dominance--lex order} on diagonal monomials of diagonal
degree $n$ as follows. First compare their decreasingly sorted height vectors
by dominance. If these sorted height vectors are unequal, then the monomial
whose sorted height vector strictly dominates the other is declared to be
larger. If the decreasingly sorted height vectors are equal, break ties by the
sorting permutation: the height vector whose sorting permutation is
lexicographically smaller is declared to be larger. Explicitly, two distinct
diagonal monomials $\mathbf m$ and $\mathbf n$, with respective height vectors
$h$ and $k$, satisfy $\mathbf m > \mathbf n$ if and only if either
\[
h^\downarrow \text{ strictly dominates } k^\downarrow\text{ (i.e., dominates it and is not equal to it)},
\]
or else
\[
h^\downarrow = k^\downarrow
\quad\text{and}\quad
\spr(h) < \spr(k)
\]
(where the $<$ sign refers to lexicographic order of one-line notations).
This is a (strict) partial order\footnote{It is easily seen to be asymmetric
and transitive.},
because dominance is only a partial order. Nevertheless, the leading term
statements below make sense: a monomial is a leading monomial of a polynomial
if it is the unique maximal monomial among the monomials appearing in that
polynomial.
Not every polynomial has a leading monomial, but if it does, then this
monomial is unique.

For $\mathbf i=(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$, put
\[
        E_{\mathbf i}=E_0^{i_0}E_1^{i_1}\cdots E_m^{i_m}.
\]
Also put
\[
        g_s=i_s+i_{s+1}+\cdots+i_m
        \qquad(1\leq s\leq m).
\]
Thus
\[
        g_1\geq g_2\geq\cdots\geq g_m\geq0.
\]

\begin{lemma}[dominance for terms of $E_{\mathbf i}$]\label{lem:E-i-dominance}
Let $w=(w_1,w_2,\ldots,w_m)$ be the height vector of a diagonal monomial appearing in
$E_{\mathbf i}$.  Then
\[
        w^\downarrow
        \text{ is dominated by }
        (g_1,g_2,\ldots,g_m).
\]
Moreover, for any permutation $\rho\in S_m$, the term
\[
        \prod_{j=0}^m \left(z_{P_j^\rho}\right)^{i_j}
\]
of $E_{\mathbf i}$ has height vector $w$ given by
\[
        w_{\rho_s}=g_s\qquad(1\leq s\leq m).
\]
\end{lemma}

\begin{proof}
Recall that $E_{\mathbf i} = E_0^{i_0} E_1^{i_1} \cdots E_m^{i_m}$,
where each $E_j$ is the sum of the $z_J$'s over all $j$-element subsets
$J \subseteq [m]$.
Thus, expanding this product, we obtain a sum of terms, each of which
is a product of such $z_J$'s. To be more specific:
A term of $E_{\mathbf i}$ is obtained by choosing, for each of the $i_j$
copies of $E_j$, a $j$-element subset $J\subseteq[m]$, and then
multiplying the $z_J$'s corresponding to all the chosen $J$'s.
In the height vector of this term, the height $w_x$ is
then the total number of chosen subsets $J$ that contain $x$.

Let $S$ be any $q$-element subset of $[m]$.  Each chosen $j$-element subset
meets $S$ in at most $\min(q,j)$ elements.  Hence
\[
        \sum_{x\in S}w_x
        \leq \sum_{j=0}^m i_j\min(q,j)
        =g_1+g_2+\cdots+g_q .
\]
Taking the maximum over all $q$-element subsets $S$ gives the desired
dominance inequality.

The final assertion follows directly from the definition of the prefixes
$P_j^\rho=\{\rho_1,\rho_2,\ldots,\rho_j\}$: the label $\rho_s$ lies in $P_j^\rho$
exactly when $j\geq s$, so it is counted $i_s+i_{s+1}+\cdots+i_m=g_s$
times.
\end{proof}

\begin{remark}
Lemma~\ref{lem:E-i-dominance} says, in particular, that the leading term of
$E_{\mathbf i}$ itself is
\[
        \prod_{j=0}^m\left(z_{\{1,2,\ldots,j\}}\right)^{i_j},
\]
with respect to the dominance--lex order.\footnote{We have not nailed
down the leading coefficient yet. (It is $1$, and this is a particular case
of Lemma~\ref{lem:unique-top-contribution} below.)}
  Indeed, the maximal sorted height
vector is $(g_1,g_2,\ldots,g_m)$, and among all terms with this sorted height
vector the lexicographically smallest sorting permutation is $12\cdots m$.
This is the usual triangularity underlying the fundamental theorem on
symmetric polynomials (see, e.g., \cite[\S 4.3, Proposition 5]{Bosch2018}),
in homogenized form.  The point of the next lemmas is
that, after multiplying by $u_\pi$, the relevant prefix order becomes
$\pi_1,\pi_2,\ldots,\pi_m$ rather than $1,2,\ldots,m$.
\end{remark}

\begin{lemma}[dominance after multiplying by $u_\pi$]\label{lem:dominance-after-u}
Let $\pi\in S_m$ and $\mathbf i=(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$.  Let $h^*$ be
the height vector of
\[
        M_{\pi,\mathbf i}=u_\pi\prod_{j=0}^m\left(z_{P_j^\pi}\right)^{i_j}.
\]
Let $h$ be the height vector of any diagonal monomial appearing in
\[
        u_\pi E_{\mathbf i}.
\]
Then $h^\downarrow$ is dominated by $(h^*)^\downarrow$.
\end{lemma}

\begin{proof}
Put
\[
        d_s=d_s^\pi=\#\{q\in\Des(\pi)\mid q\geq s\},
        \qquad
        g_s=i_s+i_{s+1}+\cdots+i_m
        \qquad(1\leq s\leq m).
\]
The factor $u_\pi$ contributes height $d_s$ to the label $\pi_s$.  Hence,
the height vector $h^*$ satisfies
\[
        h^*_{\pi_s}=d_s+g_s\qquad(1\leq s\leq m),
\]
and $\spr(h^*)=\pi$ by Lemma~\ref{lem:spr-of-M}.  In particular,
\[
        (h^*)^\downarrow=(d_1+g_1,d_2+g_2,\ldots,d_m+g_m)
\]
because $d_1 \geq d_2 \geq \cdots \geq d_m$ and
$g_1 \geq g_2 \geq \cdots \geq g_m$.

Now consider the diagonal monomial in $u_\pi E_{\mathbf i}$
whose height vector is $h$.
Let $w = (w_1, w_2, \ldots, w_m)$ be the height vector of
the corresponding monomial in $E_{\mathbf i}$.
Thus,
\[
        h_x=d_x^{\pi,\mathrm{lab}}+w_x,
        \qquad\text{where }d_{\pi_s}^{\pi,\mathrm{lab}}=d_s
\]
(since $(d_1^{\pi,\mathrm{lab}}, d_2^{\pi,\mathrm{lab}},
\ldots, d_m^{\pi,\mathrm{lab}})$ is the height vector of
$u_\pi$).
Let $S$ be a $q$-element subset of $[m]$.  Since
$d_1\geq d_2\geq\cdots\geq d_m$, the largest possible sum of the
$d$-contributions over $q$ labels is $d_1+\cdots+d_q$.  Hence
\begin{align}
        \sum_{x\in S}d_x^{\pi,\mathrm{lab}}
        \leq d_1+\cdots+d_q .
\label{pf.lem:dominance-after-u.d-ineq}
\end{align}
By the proof of Lemma~\ref{lem:E-i-dominance}, applied to the
same subset $S$, we also have
\begin{align}
        \sum_{x\in S}w_x
        \leq g_1+\cdots+g_q .
\label{pf.lem:dominance-after-u.g-ineq}
\end{align}
Adding these inequalities gives
\begin{align}
        \sum_{x\in S}h_x
        \leq \sum_{s=1}^q(d_s+g_s)
        =\sum_{s=1}^q(h^*)^\downarrow_s .
\label{pf.lem:dominance-after-u.d+g-ineq}
\end{align}
Taking the maximum over all $q$-element subsets $S$ proves the dominance
claim.
\end{proof}

\begin{lemma}[the equality case]\label{lem:dominance-equality-case}
Keep the notation of Lemma~\ref{lem:dominance-after-u}.  Assume that
$h^\downarrow=(h^*)^\downarrow$.  Then
\[
        \spr(h)\geq_{\mathrm{lex}}\pi .
\]
Moreover, if $\spr(h)=\pi$, then $h=h^*$.
\end{lemma}

\begin{proof}
Let
\[
        \sigma=\spr(h).
\]
For $q\in\{1,2,\ldots,m\}$, set
\[
        S_q=\{\sigma_1,\sigma_2,\ldots,\sigma_q\}.
\]
This is a $q$-element subset on which the sum of the entries of $h$ is
maximal.  Since $h^\downarrow=(h^*)^\downarrow$, the dominance inequality
\eqref{pf.lem:dominance-after-u.d+g-ineq} in
Lemma~\ref{lem:dominance-after-u} is an equality for $S=S_q$.  The two
inequalities \eqref{pf.lem:dominance-after-u.d-ineq}
and \eqref{pf.lem:dominance-after-u.g-ineq}
that were added in the proof of that lemma therefore must both
be equalities.  In particular,
\begin{equation}\label{eq:d-equality-for-Sq}
        \sum_{x\in S_q}d_x^{\pi,\mathrm{lab}}
        =d_1+d_2+\cdots+d_q
        \qquad(1\leq q\leq m).
\end{equation}

We now interpret this condition.  Decompose the word $\pi_1,\pi_2,\ldots,\pi_m$ into
its increasing runs\footnote{The \emph{increasing runs} of a word are
its inclusion-maximal increasing contiguous subsequences. For instance,
the increasing runs of the word $425816397$ are $4$, $258$, $16$, $39$ and $7$.}:
\[
        R_1\mid R_2\mid\cdots\mid R_t .
\]
The cuts occur exactly at the descents of $\pi$.  The sequence
$d_1,d_2,\ldots,d_m$ is constant on each run and strictly decreases when we
move from one run to the next.  Thus the labels in $R_1$ have the largest
$d$-value, the labels in $R_2$ have the next largest $d$-value, and so on.
Equation~\eqref{eq:d-equality-for-Sq}, for all $q$, says exactly that the
first $q$ entries of $\sigma$ always choose $q$ labels with largest possible
$d$-sum.  Consequently, $\sigma$ must list all labels of $R_1$ before all
labels of $R_2$, all labels of $R_2$ before all labels of $R_3$, and so on.
Indeed, if a label from a later run occurred before a label from an earlier
run, then for a suitable $q$ the set $S_q$ would contain the former but not
the latter; replacing the former by the latter would strictly increase the
left hand side of~\eqref{eq:d-equality-for-Sq}, a contradiction.

Thus $\sigma$ is obtained from $\pi$ by permuting entries only inside the
increasing runs of $\pi$.  Each such run is already written in increasing
order, and increasing order is lexicographically smallest among all orderings
of the same set of labels.  Therefore
\[
        \sigma\geq_{\mathrm{lex}}\pi .
\]

Finally, if $\spr(h)=\pi$, then $h$ and $h^*$ have the same decreasing
rearrangement and the same sorting permutation.
Thus, Lemma~\ref{lem:spr-and-rear-inj} yields $h = h^*$.
\end{proof}

\begin{lemma}[coefficient of the top contribution]\label{lem:unique-top-contribution}
Let $\pi\in S_m$ and $\mathbf i\in\NN^{m+1}$.  In the expansion of
$u_\pi E_{\mathbf i}$, the monomial $M_{\pi,\mathbf i}$
appears with coefficient $1$.
\end{lemma}

\begin{proof}
We must show that the coefficient of the monomial
\[
        M_{\pi,\mathbf i}
        =
        u_\pi\prod_{j=0}^m \left(z_{P_j^\pi}\right)^{i_j}
\]
in \(u_\pi E_{\mathbf i}\) is \(1\). Since multiplication by the monomial
\(u_\pi\) sends distinct monomials to distinct monomials, it is enough to
show that the coefficient of
\[
        \prod_{j=0}^m \left(z_{P_j^\pi}\right)^{i_j}
\]
in \(E_{\mathbf i}\) is \(1\).

We shall again use the theory of monomial orders (\cite[\S 2.2]{CoxLittleOShea2025}, \cite[\S 1.1]{deGraaf}).

For this proof only, we equip the polynomial ring $B_m$ with the
lexicographic monomial order corresponding to
\[
        a_{\pi_1}>a_{\pi_2}>\cdots>a_{\pi_m}>
        b_{\pi_1}>b_{\pi_2}>\cdots>b_{\pi_m}.
\]
We claim that, for each \(j\), the leading monomial of \(E_j\) is
\(z_{P_j^\pi}\), with coefficient \(1\). Indeed, among all \(j\)-element
subsets \(J\subseteq [m]\), the subset \(P_j^\pi=\{\pi_1,\pi_2,\ldots,\pi_j\}\)
is lexicographically first in the following sense: if \(J\neq P_j^\pi\), and
\(t\) is the first index such that \(\pi_t\) belongs to exactly one of
\(J\) and \(P_j^\pi\), then \(t\leq j\), and \(\pi_t\in P_j^\pi\setminus J\).
Thus \(z_{P_j^\pi}\) has exponent \(1\) on the variable \(a_{\pi_t}\), whereas
\(z_J\) has exponent \(0\) on this variable. Hence
\[
        z_{P_j^\pi}>z_J
\]
in our lexicographic order.

Therefore the polynomial $E_j$ has leading monomial
\[
        \LT(E_j)=z_{P_j^\pi}
        \qquad(0\leq j\leq m),
\]
with leading coefficient \(1\). Since leading monomials and leading
coefficients multiply in a monomial order, the product
\[
        E_{\mathbf i}=E_0^{i_0}E_1^{i_1}\cdots E_m^{i_m}
\]
has leading monomial
\[
        \prod_{j=0}^m \left(z_{P_j^\pi}\right)^{i_j}
\]
with coefficient \(1\).

Thus, as we have explained above,
the coefficient of \(M_{\pi,\mathbf i}\) in \(u_\pi E_{\mathbf i}\) is
also \(1\).
\end{proof}

\begin{lemma}[antichain triangularity]\label{lem:antichain-triangularity}
Let $\pi\in S_m$ and $\mathbf i=(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$. Then the
polynomial
\[
        F_{\pi,\mathbf i}:=u_\pi E_{\mathbf i}
        =u_\pi E_0^{i_0}E_1^{i_1}\cdots E_m^{i_m}\in A_m
\]
has leading chain monomial, with respect to the dominance--lex order, equal
to
\[
        M_{\pi,\mathbf i}
        =u_\pi\prod_{j=0}^m\left(z_{P_j^\pi}\right)^{i_j}.
\]
The coefficient of this leading chain monomial is $1$.
\end{lemma}

\begin{proof}
Let $h^*$ be the height vector of $M_{\pi,\mathbf i}$, and let $h$ be the
height vector of any monomial $M'$ appearing in $F_{\pi,\mathbf i}$.
Our first goal is to prove that $M_{\pi,\mathbf i} \geq M'$ in the
dominance--lex order.
By Lemma~\ref{lem:dominance-after-u}, the sorted height vector
$h^\downarrow$ is dominated by $(h^*)^\downarrow$.  If this dominance is
strict, then $M_{\pi,\mathbf i} > M'$ follows immediately.

It remains to consider the case $h^\downarrow=(h^*)^\downarrow$.  By
Lemma~\ref{lem:dominance-equality-case}, we then have
$\spr(h)\geq_{\mathrm{lex}}\pi = \spr(h^*)$ (since $\spr(h^*)=\pi$ by
Lemma~\ref{lem:spr-of-M}).
If this inequality is strict, then the tie-breaker in the
dominance--lex order again ensures $M_{\pi,\mathbf i} > M'$.

The remaining case is when $h^\downarrow=(h^*)^\downarrow$ and
$\spr(h) = \spr(h^*)$. But in this case,
Lemma~\ref{lem:dominance-equality-case} gives $h=h^*$,
which forces $M_{\pi,\mathbf i} = M'$: the two monomials have the
same height vector and the same diagonal degree, and these data determine
a diagonal monomial.

So we have shown that the monomial $M_{\pi,\mathbf i}$ is the
leading chain monomial of $F_{\pi,\mathbf i}$. It remains to
show that its coefficient is $1$.
But this follows from Lemma~\ref{lem:unique-top-contribution}.
\end{proof}

\begin{remark}
\label{rem:triangularity-not-groebner}
Lemma~\ref{lem:antichain-triangularity} is not a Gr\"obner-basis statement about the elements $E_0,E_1,\ldots,E_m$. The dominance--lex order is a partial order on the diagonal monomial basis, not a multiplicative monomial order on $B_m$.
\end{remark}

\subsection{\label{subsec:split-pf}Proof of Theorem~\ref{thm:splitting}}

We now recall once again the three nested rings we are working with:
\begin{align*}
& \ C_m = \ZZ[E_0, E_1, \ldots, E_m] \\
\subseteq & \ A_m = \left(\text{diagonal subring of $B_m$}\right)
= \bigoplus_{n \geq 0} (B_m)_{n\delta} \\
\subseteq & \ B_m = \ZZ[a_1, b_1, a_2, b_2, \ldots, a_m, b_m].
\end{align*}

\begin{proposition}\label{prop:A-basis}
The polynomials $F_{\pi,\mathbf i}$ for all pairs $(\pi, \mathbf i)$
with $\pi \in S_m$ and $\mathbf i \in \NN^{m+1}$
form a $\ZZ$-basis of $A_m$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:antichain-triangularity}, each $F_{\pi,\mathbf i}$ has leading chain monomial $M_{\pi,\mathbf i}$ with coefficient $1$. By Lemma~\ref{lem:ppartition-bijection}, the monomials $M_{\pi,\mathbf i}$ are pairwise distinct and, in fact, run over the entire chain-monomial basis of $A_m$.

Therefore, in each diagonal degree, the transition matrix from the family
$\{F_{\pi,\mathbf i}\}$
to the chain-monomial basis of $A_m$ is unitriangular after choosing any linear extension of the partial order used in Lemma~\ref{lem:antichain-triangularity}. Hence the $F_{\pi,\mathbf i}$ form a $\ZZ$-basis of $A_m$.
\end{proof}

One consequence of what we just showed is a new way to prove Lemma~\ref{lem:alg-independent}:

\begin{proof}[Second proof of Lemma~\ref{lem:alg-independent}.]
We need to show that the products $E_0^{i_0} E_1^{i_1} \cdots E_m^{i_m}$ for all $\mathbf i = (i_0, i_1, \ldots, i_m) \in \NN^{m+1}$ are $\ZZ$-linearly independent.
But these products are precisely the polynomials $F_{\pi,\mathbf i}$ with $\pi = \id \in S_m$ (since $u_\id = 1$).
Hence, they belong to the $\ZZ$-basis constructed in Proposition~\ref{prop:A-basis}.
In particular, they are $\ZZ$-linearly independent.
\end{proof}

\begin{proposition}\label{prop:A-free-over-C}
The $C_m$-module $A_m$ is free with basis
\[
        \{u_\pi\mid \pi\in S_m\}.
\]
In particular, since $u_{12\cdots m}=1$, the inclusion $C_m\hookrightarrow A_m$ has a $C_m$-linear retraction.
\end{proposition}

\begin{proof}
Since $C_m$ is the polynomial ring $\ZZ[E_0,E_1,\ldots,E_m]$ (by Lemma~\ref{lem:alg-independent}), it has a basis consisting of all monomials $E_{\mathbf i} = E_0^{i_0}\cdots E_m^{i_m}$ with $\mathbf i = (i_0, i_1, \ldots, i_m) \in \NN^{m+1}$. The products
\[
        F_{\pi,\mathbf i}=u_\pi E_0^{i_0}\cdots E_m^{i_m}
        \qquad(\pi\in S_m,\ \mathbf i\in\NN^{m+1})
\]
are precisely the elements obtained by multiplying the proposed basis elements $u_\pi$ by this monomial basis of $C_m$.

But these elements $F_{\pi,\mathbf i}=u_\pi E_0^{i_0}\cdots E_m^{i_m}$ form a $\ZZ$-basis of $A_m$, according to Proposition~\ref{prop:A-basis}.
Equivalently,
\begin{align}
        A_m=\bigoplus_{\pi\in S_m} C_m u_\pi
        \label{eq.Am=plus}
\end{align}
as a $C_m$-module.
This shows that the $C_m$-module $A_m$ is free with basis
$\{u_\pi\mid \pi\in S_m\}$.

Since the identity permutation $12\cdots m$ has no descents, we have $u_{12\cdots m}=1$; thus, in the direct sum \eqref{eq.Am=plus}, the summand for the identity permutation is exactly $C_m$. Projection onto this summand is a $C_m$-linear retraction $A_m\to C_m$.
\end{proof}

\begin{remark}[What is free after base change]
\label{rem:what-is-free}
The freeness part of Proposition~\ref{prop:A-free-over-C} is stronger than the retraction part: it says that the diagonal subring $A_m$ is a free $C_m$-module of rank $m!$, with a basis containing $1$.
Consequently, for every $C_m$-algebra $R$, the base change
\[
        R\otimes_{C_m}A_m
\]
is a free $R$-module of rank $m!$, with basis $1\otimes u_\pi$ for $\pi\in S_m$.

The analogous freeness statement for the whole ring $B_m$ is false for $m\geq2$, even if one allows an infinite basis. In fact, $B_m$ is not flat over $C_m$ for $m\geq2$. See Corollary~\ref{cor:not-flat} below for a proof of this.

Thus the freeness used in this paper is precisely the freeness of the diagonal summand $A_m$, not of all of $B_m$. What we use for $B_m$ is only that $A_m$ is a $C_m$-direct summand of $B_m$ via the multidegree projection. Hence, after any base change $C_m\to R$, the $R$-algebra
\[
        R\otimes_{C_m}B_m
\]
contains the finite free $R$-module $R\otimes_{C_m}A_m$ as an $R$-module direct summand, and in particular contains the copy of $R=R\otimes_{C_m}C_m$ as a direct summand.
This is what we will apply below.
\end{remark}

\begin{remark}[Hilbert-series consistency]\label{rem:hilbert-series-consistency}
Taking Hilbert series in the free decomposition of Proposition~\ref{prop:A-free-over-C} gives again the generating-function identity of Remark~\ref{rem:eulerian-from-bijection}. Thus the algebraic basis theorem and the labelled-antichain $P$-partition count are two explanations of the same numerical identity for Eulerian numbers.
\end{remark}

\begin{remark}[Garsia--Stanton context]\label{rem:garsia-stanton-context}
The monomials $u_\pi$ are variants of the Garsia--Stanton descent monomials (\cite[(7.21)]{GarsiaStanton1984}, \cite[(6.7)]{Garsia1980}, \cite[(2)]{Allen1994}).  The idea goes back to Garsia's and Stanton's work on group actions on Stanley--Reisner rings and invariant rings \cite{Garsia1980}, \cite{GarsiaStanton1984}.  In the classical coinvariant algebra of type $A$, the corresponding monomials form what is now usually called the Garsia--Stanton descent basis; see, for example, Adin--Brenti--Roichman \cite{AdinBrentiRoichman2005}.  The proof above can be viewed as the labelled-antichain, diagonal-monomial shadow of this construction.  A close precursor to our proof, but situated in the ordinary polynomial ring $\ZZ[x_1, x_2, \ldots, x_m]$ instead of $A_m$, appears in Allen's \cite{Allen1994}.
\end{remark}

\begin{remark}[Cohen--Macaulay and quotient-ring context]\label{rem:cm-context}
Another standard route is to identify $A_m$ with the homogeneous coordinate ring of the Segre embedding of $(\mathbb P^1)^m$, or equivalently with the Hibi ring of the Boolean lattice. This ring is Cohen--Macaulay; if we change the base ring $\ZZ$ to a field, then the elements $E_0,E_1,\ldots,E_m$ form a homogeneous system of parameters; hence they form a regular sequence. This gives the Hilbert series of $A_m/(E_0,E_1,\ldots,E_m)A_m$, after which one can lift a basis of the quotient. The present proof avoids that quotient and proves the free $C_m$-basis directly by triangularity. For background on Stanley--Reisner rings and the Cohen--Macaulay viewpoint, see \cite{StanleyCCA}.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:splitting}]
By Proposition~\ref{prop:A-free-over-C}, the inclusion $C_m\hookrightarrow A_m$ has a $C_m$-linear retraction $\rho : A_m \to C_m$.
The decomposition of $B_m$ into multihomogeneous components gives a direct sum decomposition into $C_m$-submodules according to the cosets of $\ZZ\delta$ in $\ZZ^m$, because multiplication by any $E_r$ shifts multidegree by $\delta$.
The summand corresponding to the coset of $0$ is $A_m$. Hence the multihomogeneous projection
\[
        B_m\to A_m
\]
is $C_m$-linear (even $A_m$-linear) and restricts to the identity on $A_m$. Composing this projection with the retraction $\rho : A_m\to C_m$ gives a $C_m$-linear retraction
\[
        B_m\to A_m\to C_m.
\]
This proves the theorem.
\end{proof}

\subsection{Non-freeness of the polynomial ring over the diagonal subring}

This subsection is meant to establish the non-freeness (and non-flatness) of $B_m$ as a $C_m$-module, which was claimed in Remark~\ref{rem:what-is-free}.
Other than this, it is inconsequential.

\begin{proposition}[A root syzygy among the coefficients]\label{prop:root-syzygy}
For each $i\in[m]$, we have the identity
\[
        \sum_{j=0}^m (-1)^j a_i^{m-j} b_i^j E_j=0
        \qquad \text{in the polynomial ring $B_m$.}
\]
\end{proposition}

\begin{proof}
Fix $i\in[m]$. Recall from Proposition \ref{prop:hg-vieta}
that
\[
        \sum_{j=0}^m E_jX^j
        =
        \prod_{r=1}^m (a_rX+b_r)
        \qquad \text{in the univariate polynomial ring $B_m[X]$.}
\]
Homogenizing this equality (by substituting $X/Y$ for $X$ and
multiplying the result by $Y^m$), we obtain
\[
        \sum_{j=0}^m E_jX^jY^{m-j}
        =
        \prod_{r=1}^m (a_rX+b_rY)
        \qquad \text{in the bivariate polynomial ring $B_m[X,Y]$.}
\]
Now, substitute $X=-b_i$ and $Y=a_i$ here. The right hand side becomes
\[
        \prod_{r=1}^m (a_r(-b_i)+b_ra_i),
\]
which is $0$, since its $i$-th factor is $a_i(-b_i)+b_ia_i=0$. Thus the left hand side is $0$ as well; that is,
\[
        \sum_{j=0}^m E_j(-b_i)^j a_i^{m-j}=0.
\]
In other words,
\[
        \sum_{j=0}^m (-1)^j a_i^{m-j} b_i^j E_j=0.
\]
This proves the proposition.
\end{proof}

\begin{corollary} \label{cor:not-flat}
Assume that $m \geq 2$.
Then, the $C_m$-module $B_m$ is not flat.
\end{corollary}

\begin{proof}
Taking $i=1$ in Proposition~\ref{prop:root-syzygy}, we find
\[
        a_1^mE_0-a_1^{m-1}b_1E_1+a_1^{m-2}b_1^2E_2-
        \cdots+(-1)^m b_1^mE_m=0.
\]
Hence
\[
        b_1^mE_m\in (E_0,E_1,\ldots,E_{m-1})B_m.
\]
However,
\[
        b_1^m\notin (E_0,E_1,\ldots,E_{m-1})B_m.
\]
Indeed, specialize $b_2=b_3=\cdots=b_m=0$. Then
\[
        \prod_{r=1}^m(a_rX+b_r)
        \mapsto
        (a_1X+b_1)a_2X\cdots a_mX,
\]
so the ideal $(E_0,E_1,\ldots,E_{m-1})B_m$ maps into the principal ideal
\[
        (b_1a_2a_3\cdots a_m),
\]
which does not contain $b_1^m$ when $m\geq2$.
Thus $E_m$ is a zero-divisor modulo $(E_0,E_1,\ldots,E_{m-1})B_m$. Hence
\[
        E_0,E_1,\ldots,E_m
\]
is not a regular sequence in $B_m$.
But $E_0,E_1,\ldots,E_m$ is a regular sequence in the polynomial ring $C_m=\ZZ[E_0,E_1,\ldots,E_m]$. Since flat base change preserves regular sequences, $B_m$ cannot be flat over $C_m$.
\end{proof}

In particular, $B_m$ is not free over $C_m$ for $m\geq2$. The case $m=1$ is exceptional and trivial: then $C_1=B_1$.

\section{\label{sec:split}Application to splitting arbitrary polynomials}

We now deduce some consequences for univariate polynomials.

\begin{theorem}\label{thm:main}
Let $R$ be a commutative ring, and let $m$ be a positive integer.
Let $P = p_0 + p_1 X + \cdots + p_m X^m \in R[X]$ (with $p_0, p_1, \ldots, p_m \in R$) be a univariate polynomial of degree $\leq m$.
Then there exists a commutative ring $S$ and an injective ring homomorphism $R\hookrightarrow S$ such that $P$ factors in $S[X]$ as a product of $m$ polynomials of degree at most $1$.
\end{theorem}

\begin{proof}
%
Let $A_m$, $B_m$, $C_m$, and $E_0,E_1,\ldots,E_m$ be as in Section~\ref{sec:ABC}. By Lemma~\ref{lem:alg-independent}, $C_m=\ZZ[E_0,E_1,\ldots,E_m]$ is a polynomial ring over $\ZZ$ on the generators $E_0,E_1,\ldots,E_m$. Hence there is a unique ring homomorphism
\[
        \varphi:C_m\to R,
        \qquad
        E_i\longmapsto p_i.
\]
Define
\[
        S=R\otimes_{C_m}B_m,
\]
where $R$ is regarded as a $C_m$-algebra via $\varphi$.

The inclusion $C_m\hookrightarrow B_m$ is split as a $C_m$-module map by Theorem~\ref{thm:splitting}. Tensoring this split injection with $R$ over $C_m$ yields a split injection of $R$-modules
\begin{align}
        R=R\otimes_{C_m}C_m
        \hookrightarrow
        R\otimes_{C_m}B_m=S
\label{pf:thm:main:RtoS}
\end{align}
(since split injections remain split injections under base change).
In particular, the natural ring homomorphism $R\to S$ is injective. We identify $R$ with its image in $S$,
equating each $r \in R$ with $r \otimes_{C_m} 1 \in S$.

More precisely, Proposition~\ref{prop:A-free-over-C} yields that
\[
        R\otimes_{C_m}A_m
\]
is a free $R$-module of rank $m!$, with basis $1\otimes u_\pi$ for $\pi\in S_m$, and the copy of $R$ generated by $1\otimes u_{12\cdots m}=1$ is a direct summand of this free module.  The splitting algebra $S=R\otimes_{C_m}B_m$ contains this module as an $R$-module direct summand.  Thus the construction gives not merely injectivity of $R\to S$, but a split injection of underlying $R$-modules.

The canonical ring morphism $\xi : B_m \to R \otimes_{C_m} B_m = S$ (sending each $u \in B_m$ to $1 \otimes u \in S$) sends each $E_j \in B_m$ to $1 \otimes_{C_m} E_j = \varphi\left(E_j\right) \otimes_{C_m} 1 = p_j \otimes_{C_m} 1 = p_j \in S$.
Let $\alpha_i,\beta_i\in S$ be the images of $a_i,b_i\in B_m$, respectively, under this morphism $\xi$. In $B_m[X]$ we have the universal identity
\[
        \prod_{i=1}^m(a_iX+b_i)=\sum_{j=0}^m E_jX^j
\]
(a restatement of \eqref{prop:hg-vieta:1}).
After tensoring with $R$ (that is, applying $\xi$), this becomes
\[
        \prod_{i=1}^m(\alpha_iX+\beta_i)
        =
        \sum_{j=0}^m p_jX^j
        =P
\]
in $S[X]$. Hence $P$ splits in $S[X]$ as a product of $m$ degree-$\leq1$ polynomials.
\end{proof}

\begin{proposition}\label{prop:explicit-S}
The ring $S$ constructed in the above proof of Theorem~\ref{thm:main} can be written explicitly as
\[
        S\cong
        R[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]
        \Big/
        (E_0-p_0,E_1-p_1,\ldots,E_m-p_m),
\]
where the $E_r$ are defined by the same formula as before but now interpreted inside the polynomial ring
$R[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]$:
\[
        E_r=\sum_{\substack{I\subseteq[m];\\ |I|=r}}
        \prod_{i\in I}a_i\prod_{i\notin I}b_i.
\]
\end{proposition}

In order to prove this, we need a classical property of
tensor products of algebras:

\begin{lemma}\label{lem:tensor-pushout-quotient}
Let $T$ be a commutative ring.
Let $U$ and $V$ be two $T$-algebras with structure maps
$\alpha : T \to U$ and $\beta : T \to V$.
Let $G \subseteq T$ be a subset of $T$ that generates $T$ as a ring.
Then, there is a ring isomorphism
\begin{align*}
U \otimes_T V &\longrightarrow \left(U \otimes_{\ZZ} V\right)
\Big/ \left(\alpha(g) \otimes 1 - 1 \otimes \beta(g) \mid g \in G\right) ,
\\
u \otimes_T v &\longmapsto \overline{u \otimes v},
\end{align*}
where $\overline{u \otimes v}$ denotes the residue class of the
tensor $u \otimes v \in U \otimes_{\ZZ} V$ modulo the ideal
$\left(\alpha(g) \otimes 1 - 1 \otimes \beta(g) \mid g \in G\right)$.
\end{lemma}

\begin{proof}
For each $t\in T$, set
\[
        D_t=\alpha(t)\otimes1-1\otimes\beta(t)
        \in U\otimes_{\ZZ}V,
\]
and let
\[
        I=(D_g\mid g\in G)
\]
be the ideal of $U\otimes_{\ZZ}V$ generated by the elements $D_g$ for
$g\in G$. We first claim that
\begin{equation}\label{eq:Dt-in-I}
        D_t\in I
        \qquad\text{for every }t\in T.
\end{equation}
Indeed, let
\[
        T' = \{t\in T\mid D_t\in I\}.
\]
We have $1\in T'$, since $D_1=0$. Moreover,
\[
        D_{s+t}=D_s+D_t
        \qquad\text{and}\qquad
        D_{-t}=-D_t
\]
for all $s,t\in T$; this shows that if $s, t \in T'$, then $s + t \in T'$ and $-t \in T'$ (since $I$ is an ideal).
Finally, for any $s,t \in T$, we have
\begin{align*}
        D_{st}
        &= \alpha(st) \otimes 1 - 1 \otimes \beta(st) \\
        &= \alpha(s) \alpha(t) \otimes 1 - 1 \otimes \beta(s) \beta(t)
        \qquad \left(\text{since $\alpha$ and $\beta$ are ring morphisms}\right) \\
        &= \underbrace{\alpha(s) \alpha(t) \otimes 1 - \alpha(s) \otimes \beta(t)}_{=\left(\alpha(s)\otimes1\right) (\alpha(t) \otimes 1 - 1 \otimes \beta(t))}
        + \underbrace{\alpha(s) \otimes \beta(t) - 1 \otimes \beta(s) \beta(t)}_{=(\alpha(s) \otimes 1 - 1 \otimes \beta(s)) \left(1\otimes\beta(t)\right) } \\
        &= \left(\alpha(s)\otimes1\right) \underbrace{(\alpha(t) \otimes 1 - 1 \otimes \beta(t))}_{=D_t}
         + \underbrace{(\alpha(s) \otimes 1 - 1 \otimes \beta(s))}_{=D_s} \left(1\otimes\beta(t)\right) 
        \\
        &=\left(\alpha(s)\otimes1\right) D_t
        +D_s \left(1\otimes\beta(t)\right);
\end{align*}
thus, if $s, t \in T'$, then $st \in T'$ (since $I$ is an ideal).
All this shows that $T'$ is a subring of $T$. This subring $T'$ contains $G$ by the definition of $I$.
Since $G$ generates $T$ as a ring, we conclude that $T'=T$. This proves
\eqref{eq:Dt-in-I}.

Now define the ring
\[
        Q=\left(U\otimes_{\ZZ}V\right)/I.
\]
The canonical ring homomorphism
\[
        U\otimes_{\ZZ}V\longrightarrow U\otimes_TV,
        \qquad
        u\otimes v\longmapsto u\otimes_Tv,
\]
annihilates every $D_g$ with $g\in G$
(because $\alpha(g) \otimes_T 1 = 1 \otimes_T \beta(g)$ for each $g \in G$).
Hence it induces a ring homomorphism
\begin{equation}\label{eq:Q-to-tensor}
        Q\longrightarrow U\otimes_TV,
        \qquad
        \overline{u\otimes v} \longmapsto u\otimes_T v .
\end{equation}

Conversely, consider the map
\[
        U\times V\longrightarrow Q,
        \qquad
        (u,v)\longmapsto\overline{u\otimes v},
\]
where the overline denotes the residue class modulo $I$. This map is
$\ZZ$-bilinear. It is also $T$-balanced: for all $t\in T$, $u\in U$ and
$v\in V$, we have
\begin{align*}
        \overline{\alpha(t)u\otimes v}
        -\overline{u\otimes\beta(t)v}
        &= \overline{(u \otimes v) (\alpha(t) \otimes 1 - 1 \otimes \beta(t))}
        =\overline{(u\otimes v)D_t}
        =0,
\end{align*}
where the last equality follows from~\eqref{eq:Dt-in-I}. Therefore this map
induces a $\ZZ$-linear map
\begin{equation}\label{eq:tensor-to-Q}
        U\otimes_TV\longrightarrow Q,
        \qquad
        u\otimes_T v \longmapsto\overline{u\otimes v}.
\end{equation}
The $\ZZ$-linear maps~\eqref{eq:Q-to-tensor} and~\eqref{eq:tensor-to-Q} are
mutually inverse, since their composites fix every pure tensor, and
since pure tensors generate the respective underlying abelian groups.
Consequently,~\eqref{eq:Q-to-tensor} is a bijective ring homomorphism,
so its inverse~\eqref{eq:tensor-to-Q} is a ring homomorphism as well.
Hence
\[
        U\otimes_TV
        \cong
        Q = \left(U\otimes_{\ZZ}V\right) / I
        = \left(U\otimes_{\ZZ}V\right)
        \Big/\left(\alpha(g)\otimes1-1\otimes\beta(g)\mid g\in G\right)
\]
(since $I
= (D_g\mid g\in G)
= \left(\alpha(g)\otimes1-1\otimes\beta(g)\mid g\in G\right)$).
This is precisely the isomorphism stated in the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:explicit-S}.]
Let
\[
        T=\ZZ[t_0,t_1,\ldots,t_m].
\]
By Lemma~\ref{lem:alg-independent}, the ring homomorphism
\[
        \theta:T\longrightarrow C_m,
        \qquad
        t_j\longmapsto E_j
\]
is an isomorphism. We use $\theta$ to identify $T$ with $C_m$. Under this
identification, the $C_m$-algebra structure on $R$ (given by the
ring morphism $\varphi : C_m \to R$ sending each $E_j$ to $p_j$)
becomes a $T$-algebra structure on $R$ given by the structure map
\[
        \alpha : T \longrightarrow R, \qquad
        t_j\longmapsto p_j
        \qquad(0\leq j\leq m),
\]
whereas the $C_m$-algebra structure on $B_m$ (given by $C_m
\subseteq B_m=\ZZ[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]$)
becomes a $T$-algebra structure on $B_m$ given by
\[
        \beta : T \longrightarrow B_m, \qquad
        t_j\longmapsto E_j
        \qquad(0\leq j\leq m).
\]

The elements $t_0,t_1,\ldots,t_m$ generate $T$ as a ring. Hence
Lemma~\ref{lem:tensor-pushout-quotient}, applied with
\[
        U=R,
        \qquad
        V=B_m,
        \qquad
        G=\{t_0,t_1,\ldots,t_m\},
\]
gives
\begin{align}
        S
        &=R\otimes_{C_m}B_m \notag\\
        &\cong
        \left(R\otimes_{\ZZ}B_m\right)
        \Big/
        \left(p_j\otimes1-1\otimes E_j\mid0\leq j\leq m\right).
        \label{eq:S-tensor-quotient}
\end{align}

On the other hand,
$B_m=\ZZ[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]$,
so there is a canonical $R$-algebra isomorphism
\begin{align}
        R\otimes_{\ZZ}B_m
        &\longrightarrow R[a_1,b_1,a_2,b_2,\ldots,a_m,b_m],
        \notag\\
        r\otimes f
        &\longmapsto rf.
        \label{eq:tensor-polynomial-ring}
\end{align}
Here the coefficients of $f\in B_m$ are mapped from $\ZZ$ to $R$ by the
structure homomorphism of $R$. Under~\eqref{eq:tensor-polynomial-ring}, the
element $p_j\otimes1$ maps to $p_j$, whereas $1\otimes E_j$ maps to $E_j$.
Consequently,~\eqref{eq:S-tensor-quotient} yields
\begin{align*}
        S
        &\cong
        R[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]
        \Big/
        \left(p_j - E_j\mid0\leq j\leq m\right)
        \\
        &=
        R[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]
        \Big/
        (p_0-E_0,p_1-E_1,\ldots,p_m-E_m)
        \\
        &=
        R[a_1,b_1,a_2,b_2,\ldots,a_m,b_m]
        \Big/
        (E_0-p_0,E_1-p_1,\ldots,E_m-p_m).
\end{align*}
This proves the proposition.
\end{proof}

Note that Proposition~\ref{prop:explicit-S} gives what is probably the simplest construction of $S$.
The point of Theorem~\ref{thm:splitting} is that the natural map $R\to S$ is injective for every specialization $E_i\mapsto p_i$.

\begin{theorem}[Universal property of the splitting algebra]\label{thm:universal-property}
Let $R$, $m$, $P$ and $p_0,\ldots,p_m$ be as in Theorem~\ref{thm:main}. Let
\[
        S\cong
        R[a_1,b_1,\ldots,a_m,b_m]
        \Big/
        (E_0-p_0,E_1-p_1,\ldots,E_m-p_m)
\]
be the $R$-algebra of Proposition~\ref{prop:explicit-S}, and let $\alpha_i,\beta_i\in S$ denote the images of $a_i,b_i$ in this algebra $S$.

For every $R$-algebra $T$, the map
\[
        \operatorname{Hom}_{R\text{-alg}}(S,T)
        \longrightarrow
        \left\{(c_1,d_1,\ldots,c_m,d_m)\in T^{2m}\ \middle|\
        P=\prod_{i=1}^m(c_iX+d_i)\text{ in }T[X]\right\}
\]
that sends an $R$-algebra homomorphism $f:S\to T$ to
\[
        (f(\alpha_1),f(\beta_1),\ldots,f(\alpha_m),f(\beta_m))
\]
is a bijection.
Equivalently, $S$ is universal for ordered factorizations of $P$ into exactly $m$ linear-or-constant factors.
\end{theorem}

\begin{proof}
Let $T$ be an $R$-algebra. Since $S$ is presented as a quotient of the polynomial $R$-algebra
\[
        R[a_1,b_1,\ldots,a_m,b_m],
\]
an $R$-algebra homomorphism $f:S\to T$ is the same as a choice of images
\[
        c_i=f(\alpha_i),\qquad d_i=f(\beta_i)\qquad(1\leq i\leq m)
\]
for the variables $a_i,b_i$ satisfying the defining relations of the quotient. These relations are
\[
        E_j(c_1,d_1,\ldots,c_m,d_m)=p_j
        \qquad(0\leq j\leq m),
\]
where
\[
        E_j(c_1,d_1,\ldots,c_m,d_m)
        =
        \sum_{\substack{I\subseteq[m];\\ |I|=j}}
        \prod_{i\in I}c_i\prod_{i\notin I}d_i .
\]
But these are exactly the coefficient identities obtained by expanding
\[
        \prod_{i=1}^m(c_iX+d_i)
        =
        \sum_{j=0}^m
        E_j(c_1,d_1,\ldots,c_m,d_m)X^j .
\]
Thus the defining relations hold if and only if
\[
        \prod_{i=1}^m(c_iX+d_i)=\sum_{j=0}^m p_jX^j=P
        \qquad\text{in }T[X].
\]
This proves that the displayed map is well-defined and surjective.

It remains only to note uniqueness. Once the tuple $(c_1,d_1,\ldots,c_m,d_m)$ is specified, there is a unique $R$-algebra map
\[
        R[a_1,b_1,\ldots,a_m,b_m]\to T
\]
sending $a_i\mapsto c_i$ and $b_i\mapsto d_i$. If the tuple gives a factorization of $P$, then the relations $E_j-p_j$ vanish under this map, so it factors uniquely through $S$. Hence two homomorphisms $S\to T$ with the same tuple are equal. This proves injectivity of the displayed map and completes the proof.
\end{proof}

A factorization with fewer than $m$ factors can be regarded as one with exactly $m$ factors by adjoining extra factors $0X+1$.

\section{Application to classical symmetric polynomials}

Finally, we show how the preceding theory recovers some classical properties
of ordinary polynomial rings. The basic operation is dehomogenization: we set
each $b_i$ equal to $1$ and rename each $a_i$ as $x_i$. This connection was
already hinted at in
Remark~\ref{rem:garsia-stanton-context}. The results below are not
substantially new, and the proofs have much in common with Allen's arguments
\cite{Allen1994}; nevertheless, they are useful and perhaps less widely known
than they deserve to be.

Let
\[
        R_m=\ZZ[x_1,x_2,\ldots,x_m]
\]
be the polynomial ring in the $m$ indeterminates $x_1,x_2,\ldots,x_m$. Denote
by $\Lambda_m$ the subring of $R_m$ consisting of the symmetric polynomials.
For each subset $I\subseteq[m]$, define the monomial
\[
        x_I=\prod_{i\in I}x_i\in R_m.
\]
For $0\leq r\leq m$, define
\[
        e_r=\sum_{\substack{I\subseteq[m];\\ |I|=r}}x_I.
\]
Thus $e_r$ is the $r$-th elementary symmetric polynomial; in particular,
$e_0=1$. The fundamental theorem on symmetric polynomials says that
$e_1,e_2,\ldots,e_m$ are algebraically independent over $\ZZ$ and that
\[
        \Lambda_m=\ZZ[e_1,e_2,\ldots,e_m].
\]
Consequently, the monomials
\[
        e_{\mathbf i}:=e_1^{i_1}e_2^{i_2}\cdots e_m^{i_m}
        \qquad
        \text{for all } \mathbf i=(i_1,i_2,\ldots,i_m)\in\NN^m
\]
form a $\ZZ$-basis of $\Lambda_m$.

For each $\pi\in S_m$, define the \emph{classical Garsia--Stanton descent
monomial}
\[
        v_\pi=\prod_{s\in\Des(\pi)}x_{P_s^\pi}\in R_m.
\]
For $\pi\in S_m$ and
$\mathbf i=(i_1,i_2,\ldots,i_m)\in\NN^m$, define
\[
        f_{\pi,\mathbf i}:=v_\pi e_{\mathbf i}
        =v_\pi e_1^{i_1}e_2^{i_2}\cdots e_m^{i_m}\in R_m.
\]

We now claim the following analogue of Proposition \ref{prop:A-basis}:

\begin{proposition}[classical Garsia--Stanton basis]\label{prop:R-basis}
The polynomials $f_{\pi,\mathbf i}$, where $\pi\in S_m$ and
$\mathbf i\in\NN^m$, form a $\ZZ$-basis of $R_m$.
\end{proposition}

Before we prove this, we verify a simple property of homogenized
Garsia--Stanton descent monomials:

\begin{lemma}\label{lem:b-div-u}
Let $\pi\in S_m$ and $\mathbf i=(i_0,i_1,\ldots,i_m)\in\NN^{m+1}$.
Then, the monomial $M_{\pi,\mathbf i}$ (defined in \eqref{eq:M-pi-i})
is divisible by $b_1 b_2 \cdots b_m$ if and only if $i_0 > 0$.
\end{lemma}

\begin{proof}
The ``if'' direction is easy: If $i_0 > 0$, then
$M_{\pi,\mathbf i}$ is divisible by $z_{P_0^\pi}$ (since one
of the factors in the product in \eqref{eq:M-pi-i} is
$\left(z_{P_0^\pi}\right)^{i_0}$); but
$z_{P_0^\pi} = z_{\varnothing} = b_1 b_2 \cdots b_m$,
so that $M_{\pi,\mathbf i}$ is divisible by
$b_1 b_2 \cdots b_m$.

It remains to prove the ``only if'' direction. So we assume
that $i_0 = 0$; we must show that $M_{\pi,\mathbf i}$ is not
divisible by $b_1 b_2 \cdots b_m$.

In view of $i_0 = 0$, we can drop the $j=0$ factor in the
product in \eqref{eq:M-pi-i}. Thus, \eqref{eq:M-pi-i}
rewrites as
\[
        M_{\pi,\mathbf i}
        =u_\pi\prod_{j=1}^m \left(z_{P_j^\pi}\right)^{i_j}.
\]
The right-hand side here is a product of diagonal monomials
of the form $z_{P_j^\pi}$ with $j \in [m]$; each of these
monomials contains $a_{\pi_1}$, while none of them contains
$b_{\pi_1}$. Hence, the whole product $M_{\pi,\mathbf i}$
is not divisible by $b_{\pi_1}$ either.
Therefore, a fortiori, it is not
divisible by $b_1 b_2 \cdots b_m$.
The proof of Lemma~\ref{lem:b-div-u} is complete.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:R-basis}.]
By the universal property of the polynomial ring $B_m$,
we define a ring homomorphism
\[
        \phi:B_m\longrightarrow R_m,
        \qquad
        a_i\longmapsto x_i,
        \qquad
        b_i\longmapsto1.
\]
Clearly, $\phi$ sends monomials in $B_m$ to monomials in $R_m$.
For every $I\subseteq[m]$, we have
\[
        \phi(z_I)=x_I.
\]
It follows that
\begin{align}
\label{eq:dehom-imageE}
        \phi(E_r) &=e_r
        \qquad \text{ for all }0\leq r\leq m;
        \\
\label{eq:dehom-imageu}
        \phi(u_\pi) &=v_\pi
        \qquad \text{ for all }\pi\in S_m.
\end{align}

For $\mathbf i=(i_1,i_2,\ldots,i_m)\in\NN^m$, set
\[
        \widehat{\mathbf i}=(0,i_1,i_2,\ldots,i_m)\in\NN^{m+1}.
\]
Then,
$\phi\left(E_{\widehat{\mathbf i}}\right) = e_{\mathbf i}$ by
\eqref{eq:dehom-imageE} (since $e_0 = 1$), and therefore
\eqref{eq:dehom-imageu}  yields
\begin{equation}\label{eq:dehom-F}
        \phi\left(F_{\pi,\widehat{\mathbf i}}\right)
        =f_{\pi,\mathbf i}.
\end{equation}

We transfer the triangularity of Lemma~\ref{lem:antichain-triangularity}
through $\phi$. To this end, consider a diagonal monomial of diagonal degree
$n$ and height vector $h=(h_1,h_2,\ldots,h_m)$:
\[
        M=\prod_{r=1}^m a_r^{h_r}b_r^{n-h_r}.
\]
Then
\begin{equation}\label{eq:dehom-diagonal-monomial}
        \phi(M)=x_1^{h_1}x_2^{h_2}\cdots x_m^{h_m}.
\end{equation}
For fixed $n$, distinct diagonal monomials of diagonal degree $n$
have distinct height vectors and
hence have distinct images under $\phi$. Thus the restriction
\[
        \phi:(B_m)_{n\delta}\longrightarrow R_m
\]
is injective (even though the restriction $\phi:B_m\to R_m$
to the whole ring $B_m$ is not).

Equip the ordinary monomials $x_1^{i_1} x_2^{i_2} \cdots x_m^{i_m}$
of $R_m$ with the dominance--lex order defined
exactly as in Subsection~\ref{subsec:triangularity}
but using their exponent vectors $\left(i_1,i_2,\ldots,i_m\right)$
instead of height vectors.
This order agrees,
under~\eqref{eq:dehom-diagonal-monomial}, with the dominance--lex order on
diagonal monomials of any fixed diagonal degree. Consequently,
Lemma~\ref{lem:antichain-triangularity}, together with
\eqref{eq:dehom-F}, shows that $f_{\pi,\mathbf i}$ has leading monomial
\begin{equation}\label{eq:classical-leading-monomial}
        m_{\pi,\mathbf i}
        :=\phi\left(M_{\pi,\widehat{\mathbf i}}\right),
\end{equation}
and that the coefficient of this leading monomial is $1$.
(Indeed, Lemma~\ref{lem:antichain-triangularity} (applied to
$\widehat{\mathbf i}$ instead of $\mathbf i$) shows that
$F_{\pi,\widehat{\mathbf i}}$ equals
$M_{\pi,\widehat{\mathbf i}}$ plus smaller chain monomials.
Upon application of $\phi$, this yields that
$f_{\pi,\mathbf i}$ equals
$m_{\pi,\mathbf i}$ plus smaller monomials.)

We claim that the map
\begin{equation}\label{eq:classical-leading-bijection}
        (\pi,\mathbf i)\longmapsto m_{\pi,\mathbf i}
\end{equation}
is a bijection from $S_m\times\NN^m$ to the set of ordinary monomials of
$R_m$. Indeed, let
\[
        x^h=x_1^{h_1}x_2^{h_2}\cdots x_m^{h_m}
\]
be any such monomial, and set
\[
        n=\max\{h_1,h_2,\ldots,h_m\}.
\]
Its \emph{canonical diagonal lift} is defined as the monomial
\[
        \widetilde M_h
        :=\prod_{r=1}^m a_r^{h_r}b_r^{n-h_r}\in(B_m)_{n\delta},
\]
which is the lowest-degree diagonal monomial with height
vector $\left(h_1, h_2, \ldots, h_m\right)$.
This monomial $\widetilde M_h$ is not divisible by
$b_1 b_2 \cdots b_m$ (since $n=\max\{h_1,h_2,\ldots,h_m\}$
yields $n = h_r$ for some $r$, and thus $n-h_r=0$ for this $r$).
It is, in fact, the only diagonal monomial with height
vector $\left(h_1, h_2, \ldots, h_m\right)$ that is not
divisible by $b_1 b_2 \cdots b_m$.

By Lemma~\ref{lem:ppartition-bijection}, there is a unique pair
\[
        \left(\pi,(j_0,j_1,\ldots,j_m)\right)
        \in S_m\times\NN^{m+1}
\]
such that
\[
        \widetilde M_h=M_{\pi,(j_0,j_1,\ldots,j_m)}.
\]
This pair satisfies $j_0 = 0$
(since otherwise, $M_{\pi,(j_0,j_1,\ldots,j_m)}$
would contain the factor $z_{P^\pi_0} = z_{\varnothing}
= b_1 b_2 \cdots b_m$, contradicting the fact that
$\widetilde M_h$ is not divisible by
$b_1 b_2 \cdots b_m$).
Setting
\[
        \mathbf i=(j_1,j_2,\ldots,j_m)
\]
now yields
\[
        \widetilde M_h=M_{\pi,\widehat{\mathbf i}}
        \qquad\text{and}\qquad
        x^h=m_{\pi,\mathbf i}.
\]
This proves surjectivity of the map~\eqref{eq:classical-leading-bijection}.

Its injectivity can be seen as follows: For any
$(\pi, \mathbf i) \in S_m \times \NN^m$, the
diagonal monomial $M_{\pi, \widehat{\mathbf i}}$
is the canonical diagonal lift of the monomial
$m_{\pi, \mathbf i}$ (indeed, its height vector equals
the exponent vector of $m_{\pi, \mathbf i}$ because
of \eqref{eq:classical-leading-monomial} and
\eqref{eq:dehom-diagonal-monomial}; and
Lemma~\ref{lem:b-div-u} shows that
it is not divisible by $b_1 b_2 \cdots b_m$ by
because the $(m+1)$-tuple $\widehat{\mathbf i}$ starts with
a $0$; but these two properties uniquely characterize
the canonical diagonal lift of $m_{\pi, \mathbf i}$).
Hence, the monomial
$m_{\pi, \mathbf i}$
uniquely determines the diagonal monomial
$M_{\pi, \widehat{\mathbf i}}$, and the
latter in turn uniquely determines $(\pi, \widehat{\mathbf i})$
by Lemma~\ref{lem:ppartition-bijection}, which finally uniquely
determines $(\pi, \mathbf i)$.
Thus, the map \eqref{eq:classical-leading-bijection} is
injective, and hence a bijection.

We have therefore shown that the polynomials $f_{\pi,\mathbf i}$ have
pairwise distinct leading monomials $m_{\pi,\mathbf i}$,
and these leading monomials run over the
ordinary monomial basis of $R_m$. Each $f_{\pi,\mathbf i}$ is homogeneous in
the ordinary total degree. In each such degree, choose a linear extension of
the dominance--lex order. The resulting transition matrix from the
polynomials $f_{\pi,\mathbf i}$ to the ordinary monomial basis is
unitriangular. Hence the polynomials $f_{\pi,\mathbf i}$ form a $\ZZ$-basis of
$R_m$.
\end{proof}

Thus, we obtain an analogue of Proposition \ref{prop:A-free-over-C}:

\begin{proposition}[freeness of polynomials over symmetric polynomials]
\label{prop:R-free-over-Lambda}
The $\Lambda_m$-module $R_m$ is free with basis
\[
        \{v_\pi\mid\pi\in S_m\}.
\]
In particular, since $v_{12\cdots m}=1$, the inclusion
$\Lambda_m\hookrightarrow R_m$ has a $\Lambda_m$-linear retraction.
\end{proposition}

\begin{proof}
As observed above, the polynomials $e_{\mathbf i}$, where
$\mathbf i\in\NN^m$, form a $\ZZ$-basis of $\Lambda_m$. Thus the products
\[
        v_\pi e_{\mathbf i}=f_{\pi,\mathbf i}
        \qquad \text{ for all }\pi\in S_m\text{ and } \mathbf i\in\NN^m
\]
are precisely the elements obtained by multiplying the proposed basis
elements $v_\pi$ by this $\ZZ$-basis of $\Lambda_m$.
Proposition~\ref{prop:R-basis} says that these products form a $\ZZ$-basis of
$R_m$. Equivalently,
\begin{align}
        R_m=\bigoplus_{\pi\in S_m}\Lambda_m v_\pi
        \label{eq.Rm=plus}
\end{align}
as a $\Lambda_m$-module.
In other words, the $\Lambda_m$-module $R_m$ is free with basis
$\{v_\pi\mid\pi\in S_m\}$.

The identity permutation $12\cdots m$ has no descents, so
$v_{12\cdots m}=1$. Hence, in the direct sum \eqref{eq.Rm=plus},
the summand indexed by this permutation is exactly
$\Lambda_m$. Projection onto this summand is a $\Lambda_m$-linear retraction
$R_m\to\Lambda_m$.
\end{proof}

\end{document}